\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=27mm,right=27mm,top=26mm,bottom=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdfstartpage={},
pdftitle={The smallest supports of orthogonal arrays with repeated rows},
pdfauthor={Yeongjun Kim},
pdfkeywords={orthogonal arrays, repeated rows, support size, quasi-multiple designs, projective planes, affine planes}}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\makeatletter
\let\standardenumerate\enumerate
\def\enumerate{\@beginparpenalty=10000 \standardenumerate}
\makeatother
\begin{document}
\begin{center}
{\Large\bfseries The smallest supports of orthogonal arrays\\[4pt]
with repeated rows\par}
\medskip
{\large Yeongjun Kim\par}
\smallskip
{\small Department of Mathematics Education, Seoul National University\par
\href{https://orcid.org/0000-0001-8809-2154}{ORCID 0000-0001-8809-2154}\par}
\end{center}
\begin{abstract}
Let $A$ be an orthogonal array of strength two and index $\lambda$ with $q$
columns and $q$ symbols. Thus $A$ is a multiset of $\lambda q^2$ rows, and in
any two columns every ordered pair of symbols occurs in exactly $\lambda$ of
them. Let $s$ be the number of distinct rows. It is well known that
$s\ge q^2$, with equality only if $A$ consists of $\lambda$ copies of an array
of index one, that is, of an affine plane of order $q$ without one of its
parallel classes. We prove for all $q\ge3$ and all $\lambda$ that $s=q^2$ or
$s\ge q^2+2q$. We also show that $s=q^2+2q$ holds only if
$A=tX+(\lambda-t)X'$, where $1\le t\le\lambda-1$, $X$ is an array of index one,
and $X'$ arises from $X$ by interchanging two symbols in one column. An array of
index $\lambda$ need not be a sum of arrays of index one, and we make no such
assumption. The result follows from two theorems on designs. A
$2$-$(q^2+q+1,q+1,\lambda)$ design with more than $q^2+q+1$ distinct blocks has
at least $q^2+3q+1$ of them, and a $2$-$(q^2,q,\lambda)$ design with more than
$q^2+q$ distinct blocks has at least $q^2+3q$ of them. Equality holds only for
mixtures of a plane with its image under the interchange of two points. So these
values occur only if there is a projective plane of order~$q$.
\end{abstract}
\noindent{\small\textit{Keywords.} Orthogonal arrays, repeated rows, support
size, quasi-multiple designs, projective planes, affine planes.\par
\par}
\section{Introduction}\label{sec:intro}

\subsection{The second smallest support}\label{subsec:question}

Let $q\ge3$ and $\lambda\ge1$ be integers. An \emph{orthogonal array}
$\mathrm{OA}_\lambda(q,q)$ of strength two is a multiset $A$ of rows with $q$
columns and with entries from $q$ symbols, such that in any two columns every
ordered pair of symbols occurs in exactly $\lambda$ rows. It has $\lambda q^2$
rows, and $\lambda$ is called its \emph{index}. Rows may be repeated. In the
language of designs, $A$ is a transversal design whose groups correspond to the
columns and whose blocks correspond to the rows. We write $s$ for the number of
distinct rows of $A$ and call it the \emph{size of the support}. How small can $s$
be?

Any two columns show that $s\ge q^2$. Equality holds only if $A$ consists of
$\lambda$ copies of an array of index one, and such an array is the same thing
as an affine plane of order $q$ from which one parallel class has been removed.
These facts are classical, see \cite{FH,HLT} for the corresponding statements on block
designs. We ask for the next value of $s$.

For block designs this question has a long history. Let $v$ and $k$ satisfy the
divisibility conditions for a $2$-$(v,k,1)$ design, and put
$b_0=v(v-1)/(k(k-1))$. A $2$-$(v,k,\lambda)$ design has at least $b_0$ distinct
blocks \cite{FH}, and it never has $b_0+1$, $b_0+2$ or $b_0+3$ of them
\cite[Theorem~2]{AE}. The next number $b_0+4$ does occur. Colbourn and Royle
\cite{CR} showed that it is the second smallest number of distinct blocks of a
$2$-$(v,4,2)$ design if $v\ge88$ and $v\equiv1$ or $4\pmod{12}$, and they point
out that the designs with $b_0+4$ distinct blocks are not sums of two designs
of index one. If we add the $q$ columns of $A$ as blocks, each of them $\lambda$
times, then the result of \cite{AE} gives $s\ge q^2+4$ for all arrays with
$s\ne q^2$.

For arrays with $q$ columns there is a natural candidate whose distance from the
minimum grows with $q$. Let $X$ be an array of index one, and let $X'$ be
obtained from $X$ by interchanging two symbols in one column. The interchange
alters $2q$ rows. An altered row still agrees with the original row in $q-1\ge2$
columns, whereas two different rows of an array of index one agree in at most one
column. So none of the altered rows belongs to $X$. For $\lambda\ge2$ and
$1\le t\le\lambda-1$ the array
\begin{equation}\label{eq:mixture}
  A=tX+(\lambda-t)X',
\end{equation}
which consists of $t$ copies of $X$ and $\lambda-t$ copies of $X'$, therefore
has index $\lambda$ and exactly
\[
  (q^2-2q)+2\cdot2q=q^2+2q
\]
distinct rows. Mixtures of a design with a permuted copy of itself are a
standard source of designs with repeated blocks
\cite{vLR,Jungnickel,Landgev}.

We show that $s\ge q^2+2q$ for every array with $s\ne q^2$, and that equality holds
only for the arrays \eqref{eq:mixture}. Here $q\ge3$ and $\lambda$ are arbitrary. If
$A$ is a sum of arrays of index one, this follows from known theorems on projective
planes, as we explain in Section~\ref{subsec:earlier}. In general $A$ is not such a
sum, and we do not assume it. We derive the result from two theorems on designs that
have the parameters of a multiple of a projective or of an affine plane.

\subsection{Results}\label{subsec:results}

\begin{mainthm}[Orthogonal arrays]\label{thm:arrays}
Let $q\ge3$ and $\lambda\ge1$, and let $A$ be an
$\mathrm{OA}_\lambda(q,q)$ with $s$ distinct rows. Then $s=q^2$ or
\[
  s\ge q^2+2q .
\]
In the first case $A$ consists of $\lambda$ copies of an orthogonal array of index
one. If $s=q^2+2q$, then $\lambda\ge2$ and $A=tX+(\lambda-t)X'$, where $X$ is an
orthogonal array of index one, $X'$ is obtained from $X$ by interchanging two
symbols in one column, and $1\le t\le\lambda-1$.
\end{mainthm}

The set of all $q^q$ possible rows is an array of index $q^{q-2}$ for every $q$,
whereas for $q=6$ there is no array of index one at all, because there is no affine
plane of order six \cite{BR}. So an array need not be a sum of arrays of index one.
There are also small examples in which $q$ is the order of a plane. Take the symbols
$0,1,2$. The row $000$, repeated twice, the twelve rows with exactly one entry $0$,
and the rows $112$, $121$, $211$ and $222$ form an $\mathrm{OA}_2(3,3)$ with $17$
distinct rows. It is not a sum of two arrays of index one. Indeed, suppose that it is
equal to $X+X'$, where $X$ contains $222$. Both summands contain $000$, since this is
the only row with two entries~$0$. Two different rows of $X$ agree in at most one
column, and so $X$ contains none of the rows $022$, $202$ and $220$. In any two columns
of $X$ the pairs $(0,2)$ and $(2,0)$ occur, and the third entry of these rows must
therefore be $1$. So $X$ contains the rows $012$, $021$, $102$, $201$, $120$ and $210$.
In any two columns the eight rows found so far leave only the pair $(1,1)$. Hence the
ninth row of $X$ is $111$, which does not occur in the given array. In the case of
equality in Theorem~\ref{thm:arrays} the decomposition is a part of the conclusion.

Let us regard the $q^2$ pairs consisting of a column and a symbol as points.
Each row is then a set of $q$ points, and if we add to $A$ the set of points of
every column with multiplicity $\lambda$, we obtain a $2$-$(q^2,q,\lambda)$
design with $s+q$ distinct blocks. A design with the parameters of $\lambda$ copies
of a projective or an affine plane is called a \emph{quasi-multiple} of a plane
\cite{Jungnickel}. Theorem~\ref{thm:arrays} is a consequence of
Theorem~\ref{thm:affine} below, which we deduce from the corresponding statement for
projective planes. If $\pi$ and $\pi'$ are two planes of order $q$ on the same set of
points, we write $t\pi+(\lambda-t)\pi'$ for the design that consists of $t$ copies of
$\pi$ and $\lambda-t$ copies of $\pi'$. For a permutation $\tau$ of the points let
$\pi^\tau$ be the image of $\pi$.

\begin{mainthm}[Quasi-multiples of projective planes]\label{thm:projective}
Let $q\ge2$ and $\lambda\ge1$, and let $D$ be a $2$-$(q^2+q+1,q+1,\lambda)$
design. Then $D$ has exactly $q^2+q+1$ distinct blocks or at least
\[
  q^2+3q+1
\]
distinct blocks. In the first case $D$ consists of $\lambda$ copies of a projective plane
of order $q$. If $D$ has exactly $q^2+3q+1$ distinct blocks, then $\lambda\ge2$ and
$D=t\pi+(\lambda-t)\pi^\tau$, where $\pi$ is a projective plane of order $q$, $\tau$ is
the interchange of two points, and $1\le t\le\lambda-1$.
\end{mainthm}

\begin{mainthm}[Quasi-multiples of affine planes]\label{thm:affine}
Let $q\ge3$ and $\lambda\ge1$, and let $D$ be a $2$-$(q^2,q,\lambda)$ design. Then
$D$ has exactly $q^2+q$ distinct blocks or at least
\[
  q^2+3q
\]
distinct blocks. In the first case $D$ consists of $\lambda$ copies of an affine plane of
order $q$. If $D$ has exactly $q^2+3q$ distinct blocks, then $\lambda\ge2$ and
$D=t\alpha+(\lambda-t)\alpha^\tau$, where $\alpha$ is an affine plane of order $q$,
$\tau$ is the interchange of two points, and $1\le t\le\lambda-1$.
\end{mainthm}

Conversely, the designs described in these theorems have $q^2+3q+1$ and $q^2+3q$
distinct blocks, respectively (Proposition~\ref{prop:swap}). The theorems do not
assume that there is a plane of order $q$, and the bounds do not depend on $\lambda$.
Quasi-multiples exist for every $q$, since one can take all sets of points of the
required size. For orders for which no plane is known, Jungnickel
\cite[Section~5]{Jungnickel} mentions the existence of quasi-multiples with $\lambda=2$
as an interesting problem.

\begin{corollary}[Existence]\label{cor:plane}
Let $q\ge3$ and $\lambda\ge2$. Each of the numbers $q^2+2q$, $q^2+3q+1$ and $q^2+3q$
in Theorems~\ref{thm:arrays}, \ref{thm:projective} and~\ref{thm:affine} is attained if
and only if there is a projective plane of order $q$. If there is no such plane, then
every $\mathrm{OA}_\lambda(q,q)$ has at least $q^2+2q+1$ distinct rows.
\end{corollary}

For example, every $\mathrm{OA}_\lambda(6,6)$ has at least $49$ distinct rows.

The bound for arrays also holds if there are more than $q$ columns. Let
$\mathrm{OA}_\lambda(k,q)$ denote an orthogonal array of strength two and index
$\lambda$ with $k$ columns and $q$ symbols.

\begin{corollary}[More columns]\label{cor:more}
Let $k\ge q\ge3$, and let $A$ be an $\mathrm{OA}_\lambda(k,q)$ with $s$ distinct rows.
Then $s=q^2$ or $s\ge q^2+2q$. The case $s=q^2$ is possible only for $k\le q+1$. If
$k=q+1$ and $s=q^2+2q$, then $\lambda\ge2$ and $A=tX+(\lambda-t)X'$, where $X$, $X'$ and
$t$ are as in Theorem~\ref{thm:arrays}, but with $q+1$ columns.
\end{corollary}

\begin{remark}\label{rem:small}
For some small orders the gap was known, namely for $q=2$ and $\lambda=3$ in
Theorem~\ref{thm:projective}, and for $q=3$ and all $\lambda$ in
Theorems~\ref{thm:arrays} and~\ref{thm:affine}. Indeed, a $2$-$(7,3,3)$ design has $7$,
$11$ or at least $13$ distinct blocks \cite{CM}, and a $2$-$(9,3,\lambda)$ design has
$12$, $18$ or at least $20$ distinct blocks \cite[Section~3]{AE}. So an
$\mathrm{OA}_\lambda(3,3)$ has $9$, $15$ or at least $17$ distinct rows, and the example
above has the last of these numbers. For $q=3$ the bound $s\ge15$ for $s\ne9$ can also be
read off from the list in \cite[p.~184]{FS} of the extreme points of the polytope of all
nonnegative $3\times3\times3$ arrays with line sums one.
\end{remark}

\subsection{The idea of the proof}\label{subsec:idea}

Let $D$ be a $2$-$(q^2+q+1,q+1,\lambda)$ design. We divide all multiplicities by
$\lambda$. Then the blocks containing two given points have total weight one. We call
a block \emph{full} if its weight is one and \emph{partial} otherwise. Let $a$ be the
total weight of the partial blocks. All blocks together have weight $q^2+q+1$, so there
are $q^2+q+1-a$ full blocks. A pair of points that is not contained in a full block
lies in at least two partial blocks. Counting these pairs, we find that $D$ has at
least
\begin{equation}\label{eq:support-weight}
  q^2+q+1+a
\end{equation}
distinct blocks. So we have to show that $a>0$ implies $a\ge2q$.

For a point $x$ let $a_x$ be the total weight of the partial blocks containing $x$.
This is an integer, and it is never equal to one. Let $B$ be a partial block. Every full
block has exactly one point in common with $B$, and by counting the full blocks we find
that the sum of the $q+1$ numbers $a_x$ with $x\in B$ is $q+a$. Each of these numbers is
at least two. So if $a\le2q$, then $B$ contains two points $u$ and $v$ with
$a_u=a_v=2$. There are exactly $q$ points different from $u$ and $v$ that lie neither
with $u$ nor with $v$ in a full block, and $q-1$ of them belong to $B$. Since $B$ is
partial, $u$ and $v$ lie in a second block $B'$, and this block arises from $B$ by
exchanging only one point $y$ for a point $z$. A full block containing $y$ must have a
point in common with $B'$, and so it contains $z$. Hence at most one full block contains
$y$, that is, $a_y\ge q$. The other $q$ points of $B$ contribute at least $2q$ to the
sum above. So $q+a\ge q+2q$, and we obtain $a\ge2q$.

For two projective planes the exchange of $y$ for $z$ and the bound for the full blocks
containing $y$ are the main step in Dow's proof \cite[Section~2]{Dow} that two different
planes of order $q$ on the same points have at most $q^2-q+1$ common lines. There $B$ and
$B'$ are the lines joining $u$ and $v$ in the two planes, whereas here no planes are given.

If $a=2q$, then the argument above shows that the partial blocks come in pairs
$b\cup\{P_1\}$, $b\cup\{P_2\}$ of total weight one, where $P_1$ and $P_2$ are two fixed
points. There are $2q$ such sets $b$. We regard them as the vertices of a graph, in which
two sets are adjacent if they have a common point. This graph turns out to be a complete
bipartite graph, and its two parts lead to the two planes.

For affine planes we add points at infinity. Here the full blocks of $D$ form parallel
classes, but a class can be incomplete, and some classes can be missing. We show that
every partial block belongs to at most one parallel class. If at most one class is
missing, the design can be completed, and the results for projective planes apply. If at
least two classes are missing, then $a\ge2q$ holds for trivial reasons, and the case
$a=2q$ is excluded directly.

\subsection{Relation to earlier work}\label{subsec:earlier}

\paragraph{Supports of block designs.}
The number of distinct blocks of a design with repeated blocks was studied by
van Lint and Ryser \cite{vLR} and by Foody and Hedayat \cite{FH}. The lower bound
$b_0$ and its case of equality are contained in \cite[Sections~5 and~7]{FH} and in
\cite[Corollary~2.1]{HLT}. The bound \eqref{eq:support-weight} is obtained by the
argument of \cite[Theorem~2.1]{HLT}, and the fact that $a_x\ne1$ is contained in
\cite[Lemma~2.1]{HLT} and in \cite[Theorem~1]{AE}. Van Lint and Ryser
\cite[Theorem~3.2]{vLR} also proved that no $2$-$(v,k,\lambda)$ design has exactly
$v+1$ distinct blocks. For triple systems the possible numbers of distinct blocks have
been studied in detail, see \cite{CM}. In the results that we quoted in
Section~\ref{subsec:question} the distance from the minimum is a constant. In
Theorems~\ref{thm:arrays}, \ref{thm:projective} and~\ref{thm:affine} it grows with $q$.

\paragraph{The examples.}
Van Lint and Ryser \cite[Section~4]{vLR} and Jungnickel
\cite[Section~2]{Jungnickel} obtain designs with repeated blocks by adding
permuted copies of a design. In \cite[Section~4, Case~2]{Jungnickel} the
permutation moves only points of one line, and this includes the interchange of
two points. Landgev \cite[Section~2]{Landgev} permuted the points of one group
of a transversal design and counted the distinct blocks of the union of the two
designs. For an interchange of two points he obtained $q^2+2q$. A similar
count for four columns is given in \cite[Lemma~3.1]{CR}. So the examples
\eqref{eq:mixture} are known.

\paragraph{Sums of planes.}
Suppose that $D$ is a sum of projective planes of order $q$ which are not all equal.
Then Theorem~\ref{thm:projective} follows from known results. Let $\pi$ and $\pi'$ be
two different planes in this sum. By a theorem of Dow \cite[Theorem~B, p.~200]{Dow}, two
different projective planes of order $q$ on the same set of points have at most
$q^2-q+1$ common lines. So $\pi$ and $\pi'$ differ in at least $2q$ lines, and $D$ has at
least $(q^2+q+1)+2q$ distinct blocks.

The case of exactly $q^2-q+1$ common lines is not treated in \cite{Dow}. It is contained
in a theorem of Gray and Ramsay. A \emph{Steiner trade} consists of two disjoint nonempty
families of blocks which cover the same pairs of points, and each pair at most once. If the
blocks have size $k$, then each family has at least $2k-2$ members, with equality only if
one family arises from the other by interchanging two points \cite[Theorem~3.10]{GR}. The
lines in which $\pi$ and $\pi'$ differ form a Steiner trade with $k=q+1$. Suppose that
there are exactly $2q$ such lines in each plane. Then the two families are mapped to each
other by the interchange of two points. No line of the trade is fixed by the interchange,
and so each of the $2q$ lines of $\pi$ in the trade contains exactly one of the two
points. Since $\pi$ has exactly $2q$ lines with this property, every common line contains
both points or none of them and is fixed as well. So $\pi'$ arises from $\pi$ by
interchanging two points.

Now let $D$ have exactly $q^2+3q+1$ distinct blocks. Then $\pi$ and $\pi'$ differ in
exactly $2q$ lines, and every plane in the sum consists of lines of $\pi$ and $\pi'$. It
contains the $q^2-q+1$ common lines of these two planes, because two points on a common
line lie on no other line of $\pi$ or $\pi'$. So it has at least $q^2+1$ lines in common
with $\pi$ or with $\pi'$, and it is equal to $\pi$ or to $\pi'$ by Dow's theorem.
Conversely, Theorem~\ref{thm:projective} contains Dow's theorem, see
Remark~\ref{rem:dow}.

Sums of affine planes and sums of arrays of index one can be treated in the same way.
If two affine planes on the same points differ in at most $2q$ lines, then all except
at most two parallel classes of each plane contain a common line. Two common lines are
parallel in one plane if and only if they are parallel in the other, since this means
that they are equal or disjoint. So the parallel classes that contain a common line
correspond to each other. We match the remaining classes, at most two in each plane, in
any way and add the same points at infinity to both planes. In the case of equality the
two interchanged points belong to the affine planes. Indeed, the line at infinity is a
common line and so contains both or none of them, and an interchange of two points at
infinity does not change the affine plane.

Jungnickel and Vedder \cite{JV} used Dow's theorem to show that certain quasidoubles of
projective planes have only one decomposition into two planes. Metsch \cite{Metsch}
compared two projective planes on the same set of points. By his Corollary~1.4, two
nonisomorphic planes of order $n>81$ differ in more than
$(\sqrt n-\frac12)(n+1)+1$ lines. All these results start from given planes. In our
theorems no decomposition into planes is given, and there may be none.

\paragraph{The author's research report.}
For projective planes, a part of our results is contained in the author's research report
\cite{report}, where it is stated for fractional completions of partial projective planes.
Theorem~19.5 of the report is equivalent to Proposition~\ref{prop:gap}, as we explain in
Remark~\ref{rem:fractional}. For $q\ge7$, Theorem~19.6 of the report and its proof contain
the classification in Proposition~\ref{prop:equality}. Our proof of
Proposition~\ref{prop:gap} is different from the proof in the report, and its main step is
Dow's argument, see Section~\ref{sec:gap}. We prove the classification for all $q\ge2$.
Our statements on numbers of distinct blocks and our results on affine planes and
orthogonal arrays are not in the report.

\paragraph{Multiplicities of rows.}
If some row of an $\mathrm{OA}_\lambda(k,n)$ occurs $m$ times, then
\[
  m\bigl(k(n-1)+1\bigr)\le\lambda n^2
\]
by \cite[Theorem~2.2]{Stinson}. Arrays with equality or with large $m/\lambda$
have been constructed in \cite{CSV,NLC}. For $k=n=q$ the bound reads
$m\le\lambda q^2/(q^2-q+1)$, which is weaker than the inequality $m\le\lambda$
given by two columns. Such results concern one row and do not bound the number
of distinct rows.

\paragraph{Fewer columns.}
For three columns the normalized multiplicities form a nonnegative
$q\times q\times q$ array with all line sums equal to one. Fischer and Swart
\cite[pp.~198--199]{FS} asked for the smallest support of an extreme point of
the polytope of these arrays which is not a Latin square, and this is still
open \cite{Taranenko}. For sums of two arrays with four columns, the possible
numbers of rows in which the two arrays differ were studied in \cite{DDKY}. For $q\ge4$
there are two Latin squares of order $q$ that differ only in a $2\times2$ subsquare. The
sum of the two corresponding arrays with three columns has just $q^2+4$ distinct rows,
and by Proposition~\ref{prop:fewer} this is the second smallest number for three columns.
So the term $2q$ in Theorem~\ref{thm:arrays} reflects the presence of $q$ columns. We
return to this in Section~\ref{sec:questions}.

\paragraph{What is new.}
Apart from the author's report \cite{report}, we have not found the following in the
literature: the inequalities in Theorems~\ref{thm:arrays}, \ref{thm:projective}
and~\ref{thm:affine} and the descriptions of the case of equality, in each case for
arrays or designs that are not assumed to be sums of arrays or designs of index one. The
corollaries follow from these theorems. The smallest possible numbers $q^2$, $q^2+q+1$
and $q^2+q$ with their cases of equality, the bound \eqref{eq:support-weight}, the
examples \eqref{eq:mixture} and the results on small orders in Remark~\ref{rem:small}
were known. We do not claim that the results on fewer columns in
Section~\ref{sec:questions} are new.
For sums of planes and for sums of arrays of index one, the theorems follow
from known results as described above. The main step in the proof of
Proposition~\ref{prop:gap} is Dow's argument for two planes \cite[Section~2]{Dow}, which
we carry over to weighted designs.

\subsection{Organization}\label{subsec:organization}

Section~\ref{sec:weights} introduces designs with weights and the examples. In
Sections~\ref{sec:gap} and~\ref{sec:equality} we prove Theorem~\ref{thm:projective},
first the inequality and then the case of equality. Theorem~\ref{thm:affine} is proved
in Section~\ref{sec:affine}. Section~\ref{sec:arrays} contains the proofs of
Theorem~\ref{thm:arrays} and of the corollaries. The proofs of the three theorems are
self-contained. In Section~\ref{sec:questions} we prove a weaker bound for arrays with
fewer than $q$ columns and ask how many columns are needed for the bound in
Theorem~\ref{thm:arrays}.

\section{Weighted designs}\label{sec:weights}

\subsection{Full and partial blocks}\label{subsec:full}

Let $V$ be a set of $v$ points and let $2\le k<v$. A \emph{weighted design} on
$V$ with block size $k$ is a set $\mathcal B$ of $k$-subsets of $V$, called
blocks, together with a real number $w_B>0$ for every block $B$, called its
\emph{weight}, such that
\begin{equation}\label{eq:pair}
  \sum_{B\in\mathcal B,\ x,y\in B}w_B=1
  \qquad\text{for any two different points $x,y\in V$.}
\end{equation}
In the language of graphs, a weighted design is a fractional decomposition of the
complete graph on $V$ into complete graphs with $k$ vertices. If $D$ is a
$2$-$(v,k,\lambda)$ design, then its distinct blocks form a weighted design when we
define the weight of a block as its multiplicity divided by $\lambda$. We work with
weights in most of the paper. The index $\lambda$ appears again only when we translate
the results back to designs.

The weight of a set of blocks is the sum of the weights of its members. By
\eqref{eq:pair} all weights are at most one. A block $B$ is \emph{full} if
$w_B=1$ and \emph{partial} if $w_B<1$. Let $\mathcal F$ be the set of full
blocks and $\mathcal R$ the set of partial blocks. We put
\[
  r=\frac{v-1}{k-1},\qquad b_0=\frac{v(v-1)}{k(k-1)},\qquad
  a=\sum_{B\in\mathcal R}w_B,\qquad
  a_x=\sum_{B\in\mathcal R,\ x\in B}w_B\quad(x\in V),
\]
and we always assume that $r$ and $b_0$ are integers. Counting pairs of points,
we see that the blocks containing a given point have weight $r$ and that all
blocks together have weight $b_0$. We shall need two cases. For
$v=q^2+q+1$ and $k=q+1$ we have $r=q+1$ and $b_0=q^2+q+1$. For $v=q^2$ and $k=q$
we have $r=q+1$ and $b_0=q^2+q$.

Two different points are \emph{joined} if they lie together in a full block. For a
point $x$ let $U_x$ be the set of all points $y\ne x$ that are not joined to $x$.

For designs the following facts are known, see \cite[Section~5]{FH},
\cite[Section~2]{HLT} and, for part (c), \cite[Theorem~1]{AE}. We include the
short proofs.

\begin{lemma}[Full blocks]\label{lem:full}
Let $\mathcal B$ be a weighted design with block size $k$ on a set $V$ of $v$ points for
which $r$ and $b_0$ are integers.
\begin{enumerate}
\item[\textup{(a)}] A full block has at most one point in common with every other
block. No two points of a partial block are joined.
\item[\textup{(b)}] There are $b_0-a$ full blocks, and $r-a_x$ of them contain the
point $x$. In particular $a$ and all $a_x$ are integers.
\item[\textup{(c)}] We have $|U_x|=(k-1)a_x$, and every partial block containing
$x$ is a subset of $\{x\}\cup U_x$. Moreover $a_x\ne1$, and $a_y\ge2$ for all
$y\in U_x$.
\item[\textup{(d)}] There are at least $2a$ partial blocks, and hence at least
$b_0+a$ blocks. If there are exactly $b_0$ blocks, then $a=0$. If $a=0$, then
$\mathcal B$ is a $2$-$(v,k,1)$ design.
\end{enumerate}
\end{lemma}

\begin{proof}
If a full block $B$ and another block $B'$ had two points in common, then the sum
in \eqref{eq:pair} for these points would be at least $1+w_{B'}>1$. This proves
(a). Part (b) holds because each full block has weight one.

By (a), two full blocks containing $x$ have only $x$ in common. So $x$ is joined
to $(k-1)(r-a_x)$ points, and
\[
  |U_x|=v-1-(k-1)(r-a_x)=(k-1)a_x .
\]
By (a), a partial block containing $x$ contains no point that is joined to $x$,
and so it is a subset of $\{x\}\cup U_x$. If $a_x=1$, then this set has only $k$
elements and is the only partial block containing $x$. Hence its weight is
$a_x=1$, a contradiction. If $y\in U_x$, then all blocks containing $x$ and $y$
are partial, and so $a_y\ge1$. Since $a_y$ is an integer different from one, we
have $a_y\ge2$.

For (d) we count pairs of points. There are $b_0\binom k2$ of them. By (a) and
(b), exactly $(b_0-a)\binom k2$ of these pairs are joined, and so $a\binom k2$
pairs are not joined. Each of the latter pairs lies in at least two partial
blocks, because one partial block has weight less than one. By (a) each partial
block contains exactly $\binom k2$ of them. Hence $|\mathcal R|\ge2a$ and
$|\mathcal B|\ge(b_0-a)+2a=b_0+a$. If $a=0$, then $\mathcal R$ is empty, and by
\eqref{eq:pair} any two points lie in exactly one block.
\end{proof}

\subsection{Interchanging two points}\label{subsec:swap}

We regard a plane as the set of its lines. If $\pi$ is a plane and $\tau$ is a
permutation of its points, let $\pi^\tau$ be the plane with the lines
$\ell^\tau$, $\ell\in\pi$. For two planes $\pi$ and $\pi'$ of the same order on
the same set of points, $t\pi+(\lambda-t)\pi'$ denotes the design in which the
common lines have multiplicity $\lambda$, the other lines of $\pi$ have
multiplicity $t$, and the other lines of $\pi'$ have multiplicity $\lambda-t$.
Its index is $\lambda$. The examples in the next proposition are known, see
Section~\ref{subsec:earlier}. We include the proof.

\begin{proposition}[Mixing a plane with its image]\label{prop:swap}
Let $\pi$ be a projective plane of order $q\ge2$ or an affine plane of order
$q\ge3$, and let $\tau$ be the interchange of two points $P_1$ and $P_2$. Then
the lines of $\pi$ that do not belong to $\pi^\tau$ are the $2q$ lines that
contain exactly one of the points $P_1$ and $P_2$. In particular, for
$1\le t\le\lambda-1$ the design $t\pi+(\lambda-t)\pi^\tau$ has exactly $2q$
distinct blocks more than $\pi$.
\end{proposition}

\begin{proof}
A line that contains both points or none of them is mapped to itself by $\tau$, and so
it belongs to $\pi$ and to $\pi^\tau$. Each of the points $P_1$ and $P_2$ lies on
$q$ further lines. Let $\ell$ be one of these $2q$ lines. Its image $\ell^\tau$ is
different from $\ell$ and contains all points of $\ell$ except one. These are at
least two points, because $\ell$ has at least three points. So $\ell^\tau$ is not
a line of $\pi$. Since $\tau$ is an involution, it follows that $\ell$ is not a
line of $\pi^\tau$.
\end{proof}

\section{Projective planes: the inequality}\label{sec:gap}

In this section and in the next one $q\ge2$, and $\mathcal B$ is a weighted
design with block size $q+1$ on a set $V$ of $q^2+q+1$ points. So $r=q+1$ and
$b_0=q^2+q+1$. We use the notation of Section~\ref{subsec:full}. By
Lemma~\ref{lem:full}(d), the inequality in Theorem~\ref{thm:projective} follows
from the next proposition.

\begin{proposition}[Weight of the partial blocks]\label{prop:gap}
Let $q\ge2$, let $\mathcal B$ be a weighted design with block size $q+1$ on
$q^2+q+1$ points, and let $a$ be the total weight of its partial blocks. If
$a>0$, then $a\ge2q$.
\end{proposition}

For two projective planes on the same set of points this is a theorem of Dow
\cite[Theorem~B, p.~200]{Dow}, see Remark~\ref{rem:dow}. The main step of our proof
is Dow's argument \cite[Section~2]{Dow}, which we carry over from two planes to
weighted designs. Suppose that two different planes of order $q$ on the same points
have more than $q^2-q+1$ common lines. Dow finds two points $u$ and $v$ that do not lie
together on a common line, and each of them lies on exactly $q-1$ common lines. The
lines joining $u$ and $v$ in the two planes then differ only by the exchange of a point
$y$ for a point $z$. Every common line containing $y$ also contains $z$, and so at most
one common line contains $y$. This contradicts a lower bound for the number of common
lines through a point. In Lemma~\ref{lem:exchange} two partial blocks containing $u$ and
$v$ play the role of the two lines, and these blocks need not come from planes. Dow uses
two results on partial projective planes \cite[Propositions~2.1 and~1.4]{Dow}, one to
find $u$ and $v$ and one for the lower bound. We use the first formula in
Lemma~\ref{lem:counts}(c) for both purposes, and this also prepares the case of equality.

An equivalent statement on partial projective planes is proved in a different way in
\cite[Theorem~19.5]{report}, see Remark~\ref{rem:fractional}.

We first count the full blocks that have a point in common with a given block. For a
full block $B$, part~(b) of the next lemma is contained in
\cite[Proposition~1.2]{Dow}, where $a_x$ is called the deficiency of $x$.

\begin{lemma}[Counting with full blocks]\label{lem:counts}
Let $q\ge2$, let $\mathcal B$ be a weighted design with block size $q+1$ on $q^2+q+1$
points, and let $a$, $a_x$ and $U_x$ be defined as in Section~\ref{subsec:full}.
\begin{enumerate}
\item[\textup{(a)}] Every full block has exactly one point in common with every
other block.
\item[\textup{(b)}] Let $x$ be a point and $B$ a block that does not contain $x$.
Then $B$ contains exactly $a_x$ points of $U_x$.
\item[\textup{(c)}] We have $\sum_{x\in B}a_x=q+a$ for every partial block $B$, and
$\sum_{x\in L}a_x=a$ for every full block~$L$.
\item[\textup{(d)}] Let $u$ and $v$ be two points that are not joined, and let
$a_u=a_v=2$. Then $|U_u\cap U_v|=q$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $L$ be a full block. The blocks different from $L$ that contain a given
point of $L$ have weight $q$. Counting over the $q+1$ points of $L$ we obtain
\[
  \sum_{B\ne L}w_B|B\cap L|=(q+1)q=b_0-1=\sum_{B\ne L}w_B .
\]
Here $|B\cap L|\le1$ for all $B\ne L$ by Lemma~\ref{lem:full}(a). So
$|B\cap L|=1$ for all $B\ne L$.

(b) Exactly $q+1-a_x$ full blocks contain $x$. By (a), each of them has exactly
one point in common with $B$, and these points are different, because two full
blocks containing $x$ have no other common point. So $q+1-a_x$ of the $q+1$ points
of $B$ are joined to $x$, and the other $a_x$ points belong to $U_x$.

(c) Let $B$ be a partial block. By (a), each of the $q^2+q+1-a$ full blocks has
exactly one point in common with $B$, and $q+1-a_x$ of them contain the point $x$ of
$B$. Hence
\[
  \sum_{x\in B}(q+1-a_x)=q^2+q+1-a,
\]
and this is the first formula. If $L$ is a full block, then we count the full blocks
different from $L$ in the same way. We obtain $\sum_{x\in L}(q-a_x)=q^2+q-a$, and this
is the second formula.

(d) There are $q-1$ full blocks containing $u$ and $q-1$ full blocks containing $v$,
and none of them contains both points. By (a), each of the former has exactly one
point in common with each of the latter. The $(q-1)^2$ points obtained in this way are
different, because two full blocks containing $u$ have no other common point, and the
same holds for $v$. So exactly $(q-1)^2$ points are joined to both $u$ and $v$. Each of
the points $u$ and $v$ is joined to $q(q-1)$ points. Hence
\[
  |U_u\cap U_v|=(q^2+q+1)-2-2q(q-1)+(q-1)^2=q .\qedhere
\]
\end{proof}

If $a\le2q$, then by part (c) every partial block contains two points $x$ with
$a_x=2$, and by part (d) there is little choice for the blocks that contain both of
them. The next lemma makes this precise.

\begin{lemma}[Exchanging one point]\label{lem:exchange}
Let $\mathcal B$, $a$ and $a_x$ be as in Lemma~\ref{lem:counts}. Let $0<a\le2q$, and
let $B$ be a partial block. Then $a=2q$, and $B$ contains two
points $u$ and $v$ with $a_u=a_v=2$. For any two such points there is exactly one
other block $B'$ that contains $u$ and $v$, and $w_B+w_{B'}=1$. There are points
$y\in B\setminus\{u,v\}$ and $z\notin B$ such that
\[
  B'=(B\setminus\{y\})\cup\{z\},\qquad a_y=a_z=q,\qquad
  a_x=2\quad\text{for all }x\in B\setminus\{y\}.
\]
Exactly one full block contains $y$, exactly one full block contains $z$, and these
two full blocks are equal.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:full} the $q+1$ numbers $a_x$ with $x\in B$ are integers and at least
two, and by Lemma~\ref{lem:counts}(c) their sum is $q+a\le3q$. If at most one of them
were equal to two, then their sum would be at least $2+3q$. So there are two points
$u,v\in B$ with $a_u=a_v=2$. We fix any two such points.

The points $u$ and $v$ are not joined. So all blocks containing both of them are
partial. Since these blocks have weight one, one of them is different from $B$. Let
$B'$ be such a block. The sets $B\setminus\{u,v\}$ and $B'\setminus\{u,v\}$ have $q-1$
elements. By Lemma~\ref{lem:full}(c) they are subsets of $U_u\cap U_v$, and this set
has $q$ elements by Lemma~\ref{lem:counts}(d). Since $B\ne B'$, it follows that
$B\setminus\{u,v\}$ and $B'\setminus\{u,v\}$ have exactly $q-2$ common elements. So
$B'=(B\setminus\{y\})\cup\{z\}$ with points $y\in B\setminus\{u,v\}$ and $z\notin B$.

Let $I=B\cap B'$. Then $B=I\cup\{y\}$ and $B'=I\cup\{z\}$. Consider a full block that
contains $y$. By Lemma~\ref{lem:counts}(a) it contains no point of $I$, and it has a
point in common with $B'$. So it contains $z$. In the same way every full block
containing $z$ contains $y$. At most one full block contains both points. Hence
$a_y\ge q$ and $a_z\ge q$, and
\[
  3q\ge q+a=a_y+\sum_{x\in I}a_x\ge q+2q .
\]
It follows that $a=2q$, that $a_y=q$, and that $a_x=2$ for all $x\in I$. The same
computation for $B'$ gives $a_z=q$. So exactly one full block contains $y$, exactly one
full block contains $z$, and these two blocks are equal.

It remains to show that $B'$ is the only block different from $B$ that contains $u$ and
$v$. The point $z$ is the only element of $U_u\cap U_v$ that does not belong to $B$. If
$q\ge3$, then $y$ is the only point $x$ of $B$ with $a_x=q$. If $q=2$, then $y$ is the
only point of $B\setminus\{u,v\}$. So $y$ and $z$ do not depend on the choice of $B'$.
Hence $B$ and $B'$ are the only blocks containing $u$ and $v$, and $w_B+w_{B'}=1$ by
\eqref{eq:pair}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:gap}]
If $a>0$, then there is a partial block, and Lemma~\ref{lem:exchange} shows that $a<2q$
is impossible.
\end{proof}

\begin{remark}\label{rem:dow}
Proposition~\ref{prop:gap} contains the theorem of Dow. Let $\pi$ and $\pi'$ be two
projective planes of order $q$ on the same points which have more than $q^2-q+1$
lines in common. We give weight one to the common lines and weight $\frac12$ to
all other lines of $\pi$ and $\pi'$. This is a weighted design, and $a$ is the
number of lines of $\pi$ that do not belong to $\pi'$. So $a<2q$, and hence $a=0$
and $\pi=\pi'$.
\end{remark}

\begin{remark}\label{rem:fractional}
Proposition~\ref{prop:gap} can also be stated in terms of partial projective planes. A
\emph{partial projective plane} of order $q$ consists of lines with $q+1$ points each in
a set of $q^2+q+1$ points, such that any two of the lines have exactly one point in
common. A \emph{fractional completion} assigns a nonnegative weight to every other set of
$q+1$ points such that the following holds. If the given lines have weight one, then for
any two points the sets containing both of them have total weight one. By
\cite[Theorem~19.5]{report}, a partial projective plane with more than $q^2-q+1$ lines
has at most one fractional completion, and all weights in this completion are zero or one.

This statement is equivalent to Proposition~\ref{prop:gap}. Indeed, by
Lemma~\ref{lem:counts}(a) the full blocks of a weighted design are the lines of a partial
projective plane, and the partial blocks with their weights form a fractional completion
of it. If $a<2q$, then there are more than $q^2-q+1$ full blocks. Since the weight of a
partial block is neither zero nor one, the statement implies that there are no partial
blocks, that is, $a=0$. Conversely, the given lines and the sets of positive weight in a
fractional completion form a weighted design. If there are more than $q^2-q+1$ given
lines, then $a<2q$, and so all weights in the completion are zero or one by
Proposition~\ref{prop:gap}. There is only one such completion, because the average of two
different ones would be a fractional completion with a weight $\frac12$.
\end{remark}

\section{Projective planes: the case of equality}\label{sec:equality}

We keep the assumptions of Section~\ref{sec:gap} and determine the weighted designs
with $a=2q$. For $q\ge7$ the result is contained in \cite[Theorem~19.6]{report} and its
proof, see Section~\ref{subsec:earlier}.

\begin{proposition}[Weighted designs with partial blocks of total weight $2q$]
\label{prop:equality}
Let $q\ge2$, and let $\mathcal B$ be a weighted design with block size $q+1$ on a set $V$
of $q^2+q+1$ points. Suppose that the partial blocks of $\mathcal B$ have total weight
$2q$. Then there are a projective plane $\pi$ of order $q$ on $V$, two points $P_1$ and
$P_2$ of $V$, and a real number $\theta$ with $0<\theta<1$ such that the following holds,
where $\tau$ is the interchange of $P_1$ and $P_2$. We have
$\mathcal B=\pi\cup\pi^\tau$. The full blocks are the lines in $\pi\cap\pi^\tau$,
the lines in $\pi\setminus\pi^\tau$ have weight $\theta$, and the lines in
$\pi^\tau\setminus\pi$ have weight $1-\theta$.
\end{proposition}

\begin{proof}
\emph{Two special points.} Since $a=2q>0$, there is a partial block. By
Lemma~\ref{lem:exchange} there are two points $P_1$ and $P_2$ with
$a_{P_1}=a_{P_2}=q$ and a full block $L$ containing both of them such that no other
full block contains $P_1$ or $P_2$. The sum of the numbers $a_x$ with $x\in L$ is $2q$
by Lemma~\ref{lem:counts}(c). So $a_x=0$ for the other points of $L$. By
Lemma~\ref{lem:counts}(a) every partial block has exactly one point in common with
$L$, and this point is $P_1$ or $P_2$.

We claim that $a_x=2$ for all points $x\notin L$. The point $P_1$ is joined only to
points of $L$. So $x$ and $P_1$ lie together in a partial block $B$. By
Lemma~\ref{lem:exchange} there is a point $y\in B$ with $a_y=q$ such that $a_u=2$ for
all other points $u$ of $B$. If $q\ge3$, then $y=P_1$, and hence $a_x=2$. If $q=2$, then
$a_u=2$ for all points $u$ of $B$.

\emph{The blocks without their points on $L$.} Let $\mathcal S$ be the set of all sets
$B\setminus L$ with $B\in\mathcal R$. Its members have $q$ elements. We show that every
$b\in\mathcal S$ has the following property.
\begin{equation}\label{eq:two-blocks}
  \parbox{0.84\linewidth}{The sets $b\cup\{P_1\}$ and $b\cup\{P_2\}$ are partial blocks,
  the sum of their weights is one, and no other block contains two points of $b$.}
\end{equation}
Let $B=b\cup\{P_i\}$ be a partial block with $i\in\{1,2\}$, and let $u$ and $v$ be two
points of $b$. Then $a_u=a_v=2$. By Lemma~\ref{lem:exchange} exactly one other block
$B'$ contains $u$ and $v$, and the weights of $B$ and $B'$ have sum one. This block
arises from $B$ if a point $y\in B\setminus\{u,v\}$ with $a_y=q$ is replaced by a point
$z\notin B$ with $a_z=q$, and $y$ and $z$ lie together in a full block. Here $y=P_i$. For
$q\ge3$ this holds because $a_x=2\ne q$ for all $x\in b$, and for $q=2$ it holds because
$b=\{u,v\}$. Since $L$ is the only full block containing $P_i$, we have $z\in L$. The
points $x\in L$ with $a_x>0$ are $P_1$ and $P_2$, and $z\ne P_i$. So $z$ is the other one
of the two points $P_1$ and $P_2$. This proves \eqref{eq:two-blocks}.

By \eqref{eq:two-blocks} two different members of $\mathcal S$ have at most one common
point. Every member of $\mathcal S$ contributes weight one to $a$, and so $\mathcal S$ has
exactly $2q$ members. In the same way we see that every point $x\notin L$ lies in exactly
$a_x=2$ members of $\mathcal S$.

\emph{A graph.} Let $G$ be the graph with vertex set $\mathcal S$ in which two
different members of $\mathcal S$ are adjacent if they have a common point. Every
point of $b\in\mathcal S$ lies in exactly one other member of $\mathcal S$, and
different points of $b$ lie in different ones. So every vertex of $G$ has exactly $q$
neighbours. We show that two adjacent vertices $b$ and $b'$ have the following property.
\begin{equation}\label{eq:one-neighbour}
  \parbox{0.84\linewidth}{Every other member $b''$ of $\mathcal S$ is adjacent to exactly
  one of $b$ and $b'$.}
\end{equation}
Let $x$ be the common point of $b$ and $b'$. Then $x\notin b''$, because $x$ lies in only
two members of $\mathcal S$. By Lemma~\ref{lem:counts}(b) the block $b''\cup\{P_1\}$
contains exactly two points of $U_x$. One of them is $P_1$. A point outside $L$ belongs
to $U_x$ if and only if it is different from $x$ and lies together with $x$ in a partial
block, that is, if it belongs to $(b\cup b')\setminus\{x\}$. So $b''$ contains exactly
one point of $(b\cup b')\setminus\{x\}$. Since $x$ is the only common point of $b$ and
$b'$, this proves \eqref{eq:one-neighbour}.

We fix two adjacent vertices $b$ and $b'$. Let $\mathcal S_1$ be the set of the neighbours
of $b'$, and let $\mathcal S_2$ be the set of the neighbours of $b$. Then
$b\in\mathcal S_1$ and $b'\in\mathcal S_2$, and by \eqref{eq:one-neighbour} every member
of $\mathcal S$ belongs to exactly one of the sets $\mathcal S_1$ and $\mathcal S_2$.
Each of them has $q$ elements. If two members of $\mathcal S_1$ were adjacent, then $b'$
would be adjacent to both of them, in contradiction to \eqref{eq:one-neighbour}. So no
two members of $\mathcal S_1$ are adjacent, and the same holds for $\mathcal S_2$. Since
every vertex has $q$ neighbours, each member of $\mathcal S_1$ is adjacent to all members
of $\mathcal S_2$.

\emph{The two planes.} For $b\in\mathcal S$ let $\theta_b$ be the weight of
$b\cup\{P_1\}$. Then $0<\theta_b<1$, and $b\cup\{P_2\}$ has weight $1-\theta_b$. Let
$b\in\mathcal S_1$ and $b'\in\mathcal S_2$, and let $x$ be their common point. The blocks
containing $x$ and $P_1$ are $b\cup\{P_1\}$ and $b'\cup\{P_1\}$, and so
$\theta_b+\theta_{b'}=1$. Hence there is a number $\theta$ with $\theta_b=\theta$ for all
$b\in\mathcal S_1$ and $\theta_b=1-\theta$ for all $b\in\mathcal S_2$. We put
\[
  \pi=\mathcal F\cup\bigl\{b\cup\{P_1\}:b\in\mathcal S_1\bigr\}
  \cup\bigl\{b\cup\{P_2\}:b\in\mathcal S_2\bigr\}.
\]

We show that any two points lie in exactly one member of $\pi$. This is clear for two
points that are joined, because they do not lie together in a partial block. Two
points that are not joined are not both on $L$, and neither of them is a point $x$ with
$a_x=0$, because $|U_x|=qa_x$. So we have to consider two cases. The first case is a
pair $\{P_i,x\}$ with $i\in\{1,2\}$ and $x\notin L$. The two members of $\mathcal S$ that
contain $x$ are adjacent, so exactly one of them belongs to $\mathcal S_i$, and exactly
one member of $\pi$ contains $P_i$ and $x$. The second case is a pair of points outside
$L$. By \eqref{eq:two-blocks} the blocks containing them are $b\cup\{P_1\}$ and
$b\cup\{P_2\}$ for some $b\in\mathcal S$, and exactly one of these two blocks belongs to
$\pi$. So $\pi$ is a $2$-$(q^2+q+1,q+1,1)$ design, that is, a projective plane of
order $q$.

The block $L$ contains $P_1$ and $P_2$, and the other full blocks contain neither of
them. So $\tau$ maps every full block to itself, and it interchanges $b\cup\{P_1\}$
and $b\cup\{P_2\}$ for all $b\in\mathcal S$. Hence $\pi\cup\pi^\tau=\mathcal B$ and
$\pi\cap\pi^\tau=\mathcal F$. The members of $\pi\setminus\pi^\tau$ have weight
$\theta$, and those of $\pi^\tau\setminus\pi$ have weight $1-\theta$.
\end{proof}

\begin{remark}\label{rem:dual}
The existence of $\pi$ also follows from \eqref{eq:two-blocks} and a known result on
partial projective planes. We use the notation of the proof and interchange the roles of
points and blocks. Take the $q^2+q+1$ members of $\mathcal F\cup\mathcal S$ as new points.
For every point $x\in V\setminus\{P_1,P_2\}$ the members containing $x$ form a new line
with $q+1$ elements, and any two new lines have exactly one element in common. So we
obtain a partial projective plane of order $q$ with $q^2+q-1$ lines. Every partial
projective plane of order $q$ with at least $q^2$ lines can be embedded in a projective
plane of order $q$, see \cite[p.~200]{Dow}. Here two lines have to be added. Both of them
contain $L$, and they divide $\mathcal S$ into the sets $\mathcal S_1$ and $\mathcal S_2$.
So they correspond to $P_1$ and $P_2$. In this setting $G$ is the graph that appears in
\cite[Proposition~3.1]{Dow}, for the new point $L$.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:projective}]
Let $D$ be a $2$-$(q^2+q+1,q+1,\lambda)$ design. We consider its distinct blocks with
their multiplicities divided by $\lambda$ as a weighted design. If $a=0$, then $D$
consists of $\lambda$ copies of a projective plane, and it has $q^2+q+1$ distinct
blocks. If $a>0$, then $a\ge2q$ by Proposition~\ref{prop:gap}, and by
Lemma~\ref{lem:full}(d) there are at least $q^2+q+1+a\ge q^2+3q+1$ distinct blocks.

Suppose that there are exactly $q^2+3q+1$ distinct blocks. Then $a=2q$, and we can
apply Proposition~\ref{prop:equality}. Let $t=\theta\lambda$. This is the multiplicity
in $D$ of the lines in $\pi\setminus\pi^\tau$. So $t$ is an integer with
$1\le t\le\lambda-1$. In particular $\lambda\ge2$, and
$D=t\pi+(\lambda-t)\pi^\tau$.
\end{proof}

\section{Affine planes}\label{sec:affine}

In this section $q\ge3$, and $\mathcal B$ is a weighted design with block size $q$
on a set $V$ of $q^2$ points. So $r=q+1$ and $b_0=q^2+q$. We use the notation of
Section~\ref{subsec:full}. We add points at infinity and apply the results on
projective planes. For this we have to assign the partial blocks to parallel
classes.

\begin{lemma}[Parallel classes]\label{lem:parallel}
Let $q\ge3$, let $\mathcal B$ be a weighted design with block size $q$ on $q^2$ points,
and let $\mathcal F$ be the set of its full blocks.
\begin{enumerate}
\item[\textup{(a)}] Let $L$ be a full block and $y\notin L$. Then the blocks that
contain $y$ and are disjoint from $L$ have weight one.
\item[\textup{(b)}] Call two full blocks parallel if they are equal or disjoint.
This is an equivalence relation on $\mathcal F$. A partial block that is disjoint
from one member of an equivalence class is disjoint from all members of this class.
\item[\textup{(c)}] Let $\Phi_1,\dots,\Phi_n$ be the equivalence classes, and let
$\mathcal R_i$ be the set of the partial blocks that are disjoint from the members of
$\Phi_i$. For every point $x$ the blocks in $\Phi_i\cup\mathcal R_i$ that contain
$x$ have weight one. The weight of $\Phi_i\cup\mathcal R_i$ is $q$.
\item[\textup{(d)}] We have $\mathcal R_i\cap\mathcal R_j=\varnothing$ for $i\ne j$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For each $z\in L$ the blocks containing $y$ and $z$ have weight one. By
Lemma~\ref{lem:full}(a) a block containing $y$ contains at most one point of $L$.
So the blocks that contain $y$ and meet $L$ have weight $q$. All blocks
containing $y$ have weight $q+1$.

(b) Let $L$ and $K$ be parallel to $M$, and suppose that $L\ne K$ and that $L$ and
$K$ have a common point $x$. If $x\in M$, then $L=M=K$, a contradiction. So
$x\notin M$, and $L$ and $K$ are two blocks of weight one which contain $x$ and are
disjoint from $M$. This contradicts (a). Now let $B$ be a partial block which is
disjoint from $M$, let $L$ be parallel to $M$, and suppose that $B$ and $L$ have a
common point $x$. Then $x\notin M$, and so $L\ne M$ is disjoint from $M$. The blocks
$B$ and $L$ contain $x$, are disjoint from $M$ and have weight $w_B+1>1$. This
contradicts (a) again.

(c) If $x$ lies on a member of $\Phi_i$, then it lies on exactly one of them and on
no block of $\mathcal R_i$. Suppose that $x$ lies on no member of $\Phi_i$, and let
$L\in\Phi_i$. By (a) the blocks that contain $x$ and are disjoint from $L$ have weight
one. None of them is full, because a full block disjoint from $L$ belongs to
$\Phi_i$. By (b) they are the blocks of $\mathcal R_i$ that contain $x$. This proves
the first claim. Summation over all points shows that $q$ times the weight of
$\Phi_i\cup\mathcal R_i$ is $q^2$.

(d) Let $L\in\Phi_i$ and $j\ne i$. Then $L$ does not belong to
$\Phi_j\cup\mathcal R_j$, and it has at most one point in common with each member of
this set. By (c) we have
\[
  \sum_{B\in\Phi_j\cup\mathcal R_j}w_B|B\cap L|=|L|=q
  =\sum_{B\in\Phi_j\cup\mathcal R_j}w_B .
\]
So $L$ meets every block in $\mathcal R_j$, whereas it is disjoint from the blocks in
$\mathcal R_i$.
\end{proof}

We call $\Phi_1,\dots,\Phi_n$ the \emph{parallel classes} of full blocks. Such a class
can have fewer than $q$ members. Let $\mathcal R_0$ be the set of the partial blocks that
do not belong to any of the sets $\mathcal R_1,\dots,\mathcal R_n$. By
Lemma~\ref{lem:parallel}(c) and (d), the blocks of $\mathcal R_0$ containing a given
point have weight
\[
  h=q+1-n\ge0 .
\]
Summation over all points shows that $\mathcal R_0$ has weight $hq$. Since
$\mathcal R_i$ has weight $q-|\Phi_i|$, we obtain
\begin{equation}\label{eq:affine-weight}
  a=\sum_{i=1}^n\bigl(q-|\Phi_i|\bigr)+hq .
\end{equation}

\begin{lemma}[Points at infinity]\label{lem:completion}
Let $h\le1$, that is, suppose that there are at least $q$ parallel classes of full
blocks. Let $W$ be the disjoint union of $V$ and a set of $q+1$ new points
$\infty_1,\dots,\infty_n$ and, if $h=1$, $\infty_0$. Add the point $\infty_i$ to
every block in $\Phi_i\cup\mathcal R_i$ for $1\le i\le n$ and, if $h=1$, the point
$\infty_0$ to every block in $\mathcal R_0$. Let all blocks keep their weights, and
add the set $L_\infty$ of the new points as a block of weight one. The result is a
weighted design with block size $q+1$ on the $q^2+q+1$ points of $W$. Its partial
blocks have the same total weight $a$ as those of $\mathcal B$.
\end{lemma}

\begin{proof}
There are $n+h=q+1$ new points. By Lemma~\ref{lem:parallel}(d) every block of
$\mathcal B$ gets exactly one new point, because $\mathcal R_0$ is empty if $h=0$. Two
points of $V$ lie together in the same blocks as before. By
Lemma~\ref{lem:parallel}(c) and the definition of $h$, the blocks containing a given
point of $V$ and a given new point have weight one. Two new points lie together only in
$L_\infty$. The last statement is clear.
\end{proof}

\begin{proposition}[Weight of the partial blocks in the affine case]
\label{prop:affine}
Let $q\ge3$, let $\mathcal B$ be a weighted design with block size $q$ on $q^2$ points,
and let $a$ be the total weight of its partial blocks. If $a>0$, then $a\ge2q$. If
$a=2q$, then there are at least $q$ parallel classes of full blocks, that is, $h\le1$.
\end{proposition}

\begin{proof}
If $h\ge2$, then $a\ge2q$ by \eqref{eq:affine-weight}. If $h\le1$, then the first
statement follows from Proposition~\ref{prop:gap}, applied to the design of
Lemma~\ref{lem:completion}.

Suppose that $a=2q$ and $h\ge2$. By \eqref{eq:affine-weight} we have $h=2$ and
$|\Phi_i|=q$ for all $i$. So there are $n=q-1$ classes $\Phi_i$, and each of them is
a partition of $V$. Hence every point lies on exactly $q-1$ full blocks, one from each
class. Since $a>0$, there is a partial block $B$. Let $u$ and $v$ be two points of $B$.
They are not joined. A full block containing $u$ and a full block containing $v$ are
therefore different, and they have a common point if and only if they belong to
different classes. As in the proof of Lemma~\ref{lem:counts}(d) we see that exactly
$(q-1)(q-2)$ points are joined to both $u$ and $v$. Each of the points $u$ and $v$ is
joined to $(q-1)^2$ points. Hence the number of points different from $u$ and $v$ that
are joined to neither of them is
\[
  q^2-2-2(q-1)^2+(q-1)(q-2)=q-2 .
\]
Every block containing $u$ and $v$ is partial, and its other $q-2$ points are joined to
neither $u$ nor $v$. So $B$ is the only block containing $u$ and $v$, and its weight is
one. This is a contradiction, because $B$ is partial.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:affine}]
Let $D$ be a $2$-$(q^2,q,\lambda)$ design. We consider its distinct blocks with their
multiplicities divided by $\lambda$ as a weighted design. If $a=0$, then $D$ consists
of $\lambda$ copies of an affine plane, and it has $q^2+q$ distinct blocks. If $a>0$,
then $D$ has at least $q^2+q+a\ge q^2+3q$ distinct blocks by Lemma~\ref{lem:full}(d)
and Proposition~\ref{prop:affine}.

Suppose that there are exactly $q^2+3q$ distinct blocks. Then $a=2q$ and $h\le1$. We
apply Proposition~\ref{prop:equality} to the weighted design of
Lemma~\ref{lem:completion}, and we use the notation $\pi$, $\tau$, $P_1$, $P_2$ and
$\theta$ of this proposition. The full blocks are the lines in $\pi\cap\pi^\tau$. By
Proposition~\ref{prop:swap} each of them contains both or none of the points $P_1$
and $P_2$.

In particular this holds for $L_\infty$. Suppose that $P_1$ and $P_2$ lie on
$L_\infty$. At least one of them, say $P_1$, is different from $\infty_0$, and so
$P_1=\infty_i$ with $i\ge1$. The class $\Phi_i$ is not empty. So there is a full block
that contains $\infty_i$ and no other new point, a contradiction. Hence $P_1$ and
$P_2$ are points of $V$. If we remove $L_\infty$ and its points from $\pi$, we obtain
an affine plane $\alpha$ of order $q$ on $V$. The interchange $\tau$ fixes all points of
$L_\infty$, and so the same procedure turns $\pi^\tau$ into $\alpha^\tau$.

Let $t=\theta\lambda$. This is the multiplicity in $D$ of the lines in
$\alpha\setminus\alpha^\tau$. So $t$ is an integer with $1\le t\le\lambda-1$. In
particular $\lambda\ge2$, and $D=t\alpha+(\lambda-t)\alpha^\tau$.
\end{proof}

\section{Orthogonal arrays}\label{sec:arrays}

Let $q\ge3$, and let $A$ be an $\mathrm{OA}_\lambda(q,q)$. As in
Section~\ref{subsec:results} we regard the $q^2$ pairs $(i,\sigma)$ consisting of a
column $i$ and a symbol $\sigma$ as points. A row is the set of the $q$ points
$(i,\sigma)$ such that $\sigma$ is its entry in the column $i$, and a column is the
set of its $q$ points. Let $D_A$ consist of the rows of $A$, with their
multiplicities, and of the $q$ columns, each of them with multiplicity $\lambda$. Two
points of different columns lie together in $\lambda$ rows and in no column, and two
points of the same column lie together in no row and in one column. So $D_A$ is a
$2$-$(q^2,q,\lambda)$ design. No row is equal to a column. Hence $D_A$ has $s+q$
distinct blocks if $A$ has $s$ distinct rows.

If $A$ has index one, then $D_A$ is an affine plane of order $q$ in which the columns
form a parallel class. Conversely, let $\alpha$ be an affine plane of order $q$ with a
parallel class $\Phi$. We take the lines in $\Phi$ as columns and label the $q$
points of each of them by the $q$ symbols. Every other line of $\alpha$ has exactly
one point in common with each line in $\Phi$. So these lines are the rows of an
orthogonal array of index one.

\begin{proof}[Proof of Theorem~\ref{thm:arrays}]
By Theorem~\ref{thm:affine} the design $D_A$ has exactly $q^2+q$ or at least $q^2+3q$
distinct blocks. So $s=q^2$ or $s\ge q^2+2q$.

Let $s=q^2$. By Theorem~\ref{thm:affine} the design $D_A$ consists of $\lambda$ copies of
an affine plane. The columns form a parallel class of this plane, and the other lines
are the rows of an orthogonal array $X$ of index one. So $A$ consists of $\lambda$ copies
of $X$.

Let $s=q^2+2q$. By Theorem~\ref{thm:affine} we have $\lambda\ge2$ and
$D_A=t\alpha+(\lambda-t)\alpha^\tau$, where $\alpha$ is an affine plane, $\tau$ is the
interchange of two points $P_1$ and $P_2$, and $1\le t\le\lambda-1$. The columns have
multiplicity $\lambda$ and are therefore lines of both planes. By
Proposition~\ref{prop:swap} each column contains both or none of the points $P_1$ and
$P_2$. So $P_1$ and $P_2$ lie in the same column, and $\tau$ maps every column to
itself. If we remove the columns from $\alpha$ and from $\alpha^\tau$, we obtain two
orthogonal arrays $X$ and $X'$ of index one. The array $X'$ arises from $X$ by
interchanging two symbols in one column, and $A=tX+(\lambda-t)X'$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:plane}]
An affine plane of order $q$ exists if and only if a projective plane of order $q$
exists. If one of the bounds is attained, then there is a plane of order $q$ by
Theorem~\ref{thm:arrays}, \ref{thm:projective} or~\ref{thm:affine}. The converse
follows from Proposition~\ref{prop:swap} and from the examples \eqref{eq:mixture}.
If an $\mathrm{OA}_\lambda(q,q)$ has $q^2$ or $q^2+2q$ distinct rows, then by
Theorem~\ref{thm:arrays} there is an array of index one and hence an affine plane of
order $q$. This proves the last statement.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:more}]
Suppose that $s<q^2+2q$. The restriction of $A$ to any $q$ columns is an
$\mathrm{OA}_\lambda(q,q)$ with at most $s$ distinct rows. By
Theorem~\ref{thm:arrays} it has exactly $q^2$ distinct rows. In two given columns
all $q^2$ pairs of symbols occur, so each pair occurs in only one distinct row of the
restriction. Hence two distinct rows of the restriction agree in at most one column.
If two distinct rows of $A$ agreed in two columns, we could choose $q\ge3$ columns that
contain these two columns and a column in which the rows differ. This is a
contradiction. So two distinct rows of $A$ agree in at most one column, each pair of
symbols in two given columns occurs in only one distinct row, and $s=q^2$.

Now let $s=q^2$. Then again each pair of symbols in two given columns occurs in only
one distinct row. Fix a row. In each of the $k$ columns exactly $q-1$ other distinct
rows agree with it, and these $k(q-1)$ rows are different. So $1+k(q-1)\le q^2$ and
$k\le q+1$.

Finally, let $k=q+1$ and $s=q^2+2q$. As points we take the $q^2+q$ pairs of a column and
a symbol and one more point $\infty$. As blocks we take the rows of $A$ and, for every
column, the set consisting of $\infty$ and the points of this column, with multiplicity
$\lambda$. This is a $2$-$(q^2+q+1,q+1,\lambda)$ design with $s+q+1=q^2+3q+1$ distinct
blocks. By Theorem~\ref{thm:projective} we have $\lambda\ge2$, and the design is equal to
$t\pi+(\lambda-t)\pi^\tau$, where $\tau$ is the interchange of two points $P_1$ and $P_2$.
The $q+1$ blocks containing $\infty$ have multiplicity $\lambda$ and are therefore lines
of both planes. By Proposition~\ref{prop:swap} each of them contains both or none of the
points $P_1$ and $P_2$. Two of these blocks have only the point $\infty$ in common. So
$\infty$ is different from $P_1$ and $P_2$, and these two points lie in the same column. If
we remove the lines containing $\infty$ from $\pi$ and from $\pi^\tau$, we obtain two
arrays $X$ and $X'$ of index one with $A=tX+(\lambda-t)X'$, and $X'$ arises from $X$ by
interchanging two symbols in one column.
\end{proof}

\section{Fewer columns}\label{sec:questions}

If an array has fewer than $q$ columns, then the second smallest number of distinct
rows can be much closer to $q^2$ than in Theorem~\ref{thm:arrays}. The first part of
the following proposition corresponds to the theorem of Arian-Nejad and Emami on block
designs \cite[Theorem~2]{AE} that we quoted in Section~\ref{subsec:question}.

\begin{proposition}[Arrays with fewer columns]\label{prop:fewer}
Let $3\le k\le q$ and $\lambda\ge1$, and let $A$ be an $\mathrm{OA}_\lambda(k,q)$ with
$s$ distinct rows. Then $s=q^2$ or $s\ge q^2+4$. For $k=3$, $q\ge4$ and $\lambda\ge2$
there are arrays with $s=q^2+4$.
\end{proposition}

\begin{proof}
As in Section~\ref{sec:arrays} we regard a row as a set of points, one in each column.
We give weights to the distinct rows by dividing their multiplicities by $\lambda$.
Then the rows containing two given points of different columns have weight one, the rows
containing a given point have weight $q$, and all rows together have weight $q^2$. We
call a row full if its weight is one and partial otherwise. Let $a$ be the total weight
of the partial rows, and for a point $x$ let $a_x$ be the weight of the partial rows
containing $x$. We argue as in the proof of Lemma~\ref{lem:full}, but we count only
pairs of points in different columns.

There are $q^2-a$ full rows, and $q-a_x$ of them contain $x$. So $a$ and all $a_x$ are
integers. A full row has at most one point in common with every other row. Consider a
column that does not contain $x$. The full rows containing $x$ contain $q-a_x$ different
points of this column, and a partial row containing $x$ contains one of the other $a_x$
points. If $a_x=1$, then this determines all points of a partial row containing $x$. So
there is only one such row, and its weight is $a_x=1$, a contradiction. Hence
$a_x\ne1$.

There are $q^2\binom k2$ pairs of points in different columns. The full rows contain
$(q^2-a)\binom k2$ of them, and so $a\binom k2$ of these pairs lie in no full row. Each
of the latter pairs lies in at least two partial rows, because a partial row has weight
less than one. A partial row contains $\binom k2$ pairs. So there are at least $2a$
partial rows, and $s\ge(q^2-a)+2a=q^2+a$.

Suppose that $s\ne q^2$. Then $a>0$, and there is a point $x$ with $a_x>0$. So
$a_x\ge2$. Consider again a column that does not contain $x$, and let $y$ be one of its
$a_x$ points that lie in no full row together with $x$. The rows containing $x$ and $y$
are partial and have weight one. So $a_y\ge1$, and hence $a_y\ge2$. Each partial row
contains exactly one point of the column. So $a$ is the sum of the numbers $a_y$ over
all points $y$ of the column, and we obtain $a\ge2a_x\ge4$ and $s\ge q^2+4$.

Now let $k=3$, $q\ge4$ and $\lambda\ge2$. The sequences $1,2,3,4,\dots,q$ and
$2,1,4,5,\dots,q,3$ are the rows of a $2\times q$ Latin rectangle. By Hall's marriage
theorem it can be completed to a Latin square. If we interchange the symbols $1$ and $2$
in the four cells in the first two rows and the first two columns, we obtain a second
Latin square. The triples consisting of a row, a column and the symbol in the
corresponding cell form two arrays $X$ and $X'$ of index one, and each of them has
exactly four rows that do not belong to the other one. So $X+(\lambda-1)X'$ is an
$\mathrm{OA}_\lambda(3,q)$ with $(q^2-4)+2\cdot4=q^2+4$ distinct rows.
\end{proof}

Let $k,q\ge3$, and suppose that there is an $\mathrm{OA}_1(k,q)$. Then interchanging two
symbols in one column as in \eqref{eq:mixture} gives arrays with $q^2+2q$ distinct rows.
So the second smallest number of distinct rows lies between $q^2+4$ and $q^2+2q$. For
$k=3$ and $q\ge4$ it is equal to $q^2+4$ by Proposition~\ref{prop:fewer}, and for $k=q$
and $k=q+1$ it is equal to $q^2+2q$ by Theorem~\ref{thm:arrays} and
Corollary~\ref{cor:more}. If $A$ is a sum of arrays of index one which are not all equal,
then the theorem of Gray and Ramsay \cite[Theorem~3.10]{GR} quoted in
Section~\ref{subsec:earlier} gives the bound $s\ge q^2+2k-2$, which is stronger than
Proposition~\ref{prop:fewer} for $k\ge4$.

The second smallest number can be smaller than $q^2+2q$ also for $k\ge4$. Let $q=q_0^m$,
where $q_0$ is a prime power and $m\ge2$, let $3\le k\le q_0$, and let $c_1,\dots,c_k$ be
different elements of the subfield $\mathbb F_{q_0}$ of $\mathbb F_q$. The rows
$(uc_1+v,\dots,uc_k+v)$ with $u,v\in\mathbb F_q$ form an array $X$ of index one, and
those with $u,v\in\mathbb F_{q_0}$ form an $\mathrm{OA}_1(k,q_0)$ with symbols in
$\mathbb F_{q_0}$. We interchange two symbols in one column of this subarray only. The
altered subarray is again an $\mathrm{OA}_1(k,q_0)$ with the same symbols, and so we
obtain a second array $X'$ of index one. The interchange alters $2q_0$ rows, and none of
the altered rows belongs to $X$, because each of them agrees with the original row in
$k-1\ge2$ columns. Hence $X+X'$ has only $(q^2-2q_0)+2\cdot2q_0=q^2+2q_0$ distinct rows.

\begin{question}\label{q:columns}
Let $q\ge4$ be a prime power. What is the smallest $k\ge3$ such that, for all $\lambda$,
every $\mathrm{OA}_\lambda(k,q)$ has exactly $q^2$ or at least $q^2+2q$ distinct rows? How
does this $k$ depend on $q$?
\end{question}

If a number $k\ge3$ has the property in the question, then so does $k+1$. This follows by
restriction to $k$ columns as in the proof of Corollary~\ref{cor:more}. So it is enough to
know the smallest such $k$. It is at most $q$ by Theorem~\ref{thm:arrays}, and it is larger
than three by Proposition~\ref{prop:fewer}. For $q=4$ it is therefore equal to four. In the
example above it is larger than $q_0$. Since $q$ is a prime power, there is an
$\mathrm{OA}_1(q+1,q)$. So the number $q^2+2q$ occurs for all $k$ with $3\le k\le q+1$, and
it is the second smallest number of distinct rows if and only if $k$ has the property in the
question.

The proof of Theorem~\ref{thm:arrays} does not extend to $k<q$. Let $T$ be a full row
and let $y$ be a point that does not belong to $T$. For each of the $k-1$ points of $T$
in the other columns, the rows containing this point and $y$ have weight one. So the
rows that contain $y$ and do not meet $T$ have weight $q-k+1$. For $k=q$ this number is
one. This is the reason why the full rows form parallel classes to which the partial
rows can be assigned, see Lemma~\ref{lem:parallel}. For $k<q$ two different full rows
containing $y$ can both be disjoint from $T$. So there are no such classes in general,
and we do not know how to complete the array to a weighted design with more columns.

For $k=3$ we quoted in Section~\ref{subsec:earlier} the question of Fischer and Swart
\cite{FS} about the supports of the extreme points of the polytope of normalized arrays.
The arrays constructed in the proof of Proposition~\ref{prop:fewer} do not answer this
question. They are mixtures of two arrays of index one, and so they do not give extreme
points.

\paragraph{Research and writing.}
Yeongjun Kim directed the research. ChatGPT and Codex (OpenAI) contributed
to the mathematical arguments, computations and drafting. Claude Code
(Anthropic) contributed to writing, checking proofs and revising the text.
These checks were internal.

\end{document}